\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Single-prime gluing does not produce independent arithmetic directions},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Arithmetic geometry. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\hZ}{\widehat{\Z}}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Fin}{Fin}
\DeclareMathOperator{\FEt}{FEt}
\DeclareMathOperator{\FDD}{FDD}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\id}{id}
\title[Single-prime gluing]{Single-prime gluing does not produce\\independent arithmetic directions}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{December 2026}
\begin{document}
\begin{abstract}
Let $\Pi$ be the Galois group of the maximal extension of $\Q$ unramified
outside a finite set of primes and $\infty$. A geometry for two-legged
absolute shtukas over $\Z$ should have finite covers classified by
$\Pi\times\Pi$, with the two legs as independent axes. We consider descent
data on graphs: three copies of the arithmetic base joined through local
blocks at unramified primes, each block a product of two local Galois groups
at one prime, as provided by Drinfeld's lemma, or at two primes. Gluing is
up to isomorphism along each edge, and there are no higher cells. For every
such diagram, with any number of blocks and any cycles, every nonabelian
finite quotient of $\Pi$ yields a connected finite cover that does not come
from $\Pi\times\Pi$. The argument applies equally over a function field,
where Drinfeld's lemma succeeds through the product of curves, which is not
a local block. If one instead fixes Frobenius representatives, the product
is recovered when they exhaust every finite quotient, and it can fail for
other choices. Exhaustive choices exist for every $N$ by Chebotarev density,
and failing ones exist for instance for $N=23$. For
diagrams of schemes, nilpotent Cartier thickenings do not change the finite
covers. Neither does sheafifying the same diagram in $\infty$-topoi. Within
this formalism, independent arithmetic directions therefore require a vertex
that is not a local block, a fixed choice of paths, or gluing data of a
different shape.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Fix an integer $N>1$ and put $\Pi=\pi_1^{\et}(\Spec\Z[1/N])$, the Galois
group of the maximal extension of $\Q$ unramified outside $N\infty$. Let $S$ be
the set of primes not dividing $N$. For $p\in S$ write $G_p=\Gal(\overline{\Q}_p/\Q_p)$,
$U_p=\pi_1^\et(\Spec\Z_p)\cong\hZ$ for its unramified quotient, and
$\iota_p\colon G_p\to\Pi$ for a decomposition map. It is defined up to
conjugation in $\Pi$ and factors through $U_p$.

Over a function field $\F_q(X)$, Drinfeld's lemma identifies the fundamental
group of a product of curves divided by a partial Frobenius with the product
of the fundamental groups. This is the mechanism by which the legs of a shtuka
carry independent Galois actions. Over $\Z$ there is no base field over which
to form the product. For two distinct primes $p\neq q$ one has
$\F_p\otimes_\Z\F_q=0$, so no affine test object is local at both. A natural
strategy is therefore to glue a candidate space from pieces each of which only
involves one or two local fields. At a single prime $p$, Drinfeld's lemma for
diamonds \cite{SW,Ked,CKZ} provides a block whose fundamental group is $G_p\times G_p$.
Mixed-prime blocks can be formed as external products of the local classifying
topoi. The question is whether some diagram of such pieces, attached to copies
of the arithmetic base, has finite covers classified by $\Pi\times\Pi$.

The first paper on this problem \cite{DA} treated it at the level of profinite
groups. For a group $G$ over $\Pi\times\Pi$ generated by a diagonal and by local
pairs, its Theorem~1 shows that comparison is an isomorphism exactly when the
opposite local legs at distinct primes commute elementwise and the leg characters
are global. Its proposition on locality shows that the universal group generated
by the local data fails the first condition when $\Pi$ has a nonabelian finite
quotient. Theorem~A below is close in spirit to that proposition. It differs in two
respects. First, we add global copies of the base, so that each leg carries a
global action of $\Pi$ and not only the local images. Second, we glue up to
isomorphism along each edge, as a gluing of topoi does, instead of using fixed
embeddings of the local groups. Elementwise conditions such as those of
\cite[Theorem~1]{DA} presuppose such embeddings. Theorem~B shows that fixing them
changes the answer, in a way that depends on the choice.

In group-theoretic terms, the fundamental group of our diagrams is the profinite
colimit of a graph of profinite groups, as in \cite{Rib} but with edge maps that need
not be injective, whose edge groups have procyclic image in every finite quotient.
That such a colimit does not force two vertex groups to commute is
expected. The point of the paper is to state the resulting obstruction for the
diagrams that arise in the problem, with explicit witnesses, and to separate it from
the role of chosen paths.

\subsection{Diagrams of local blocks}
A \emph{standard diagram} (Definition~\ref{def:standard}) has three global vertices
$1,2,\Delta$, each a copy of the base with group $\Pi$, and any family of local blocks.
A block at $(p,q)$ with $p,q\in S$ has group $H_p\times H_q$, where each factor is
$G$ or $U$ at the corresponding prime. Its first factor is attached to vertex $1$,
its second to vertex $2$, and when $p=q$ its diagonal to vertex $\Delta$.
Any subset of these edges may be used. There may be infinitely many blocks,
several at the same pair, and cycles. The finite covers of the glued diagram
form a Galois category $\FDD(\cD)$ of finite descent data
(Definition~\ref{def:fdd}). A comparison with $\Pi\times\Pi$ is an exact functor
$c\colon\Fin(\Pi\times\Pi)\to\FDD(\cD)$ which restricts to the first axis,
the second axis and the diagonal on the three global vertices.

\begin{theoremA}[Theorem~\ref{nogo}]
Let $\cD$ be a connected standard diagram containing the three global vertices,
and let $\pi\colon\Pi\to Q$ be a continuous surjection onto a finite nonabelian
group. Then $\FDD(\cD)$ contains a connected object with $|Q|$ points that is
not isomorphic to $c(X)$ for any comparison $c$ and any finite $\Pi\times\Pi$-set $X$.
If the graph of $\cD$ contains a cycle, there is also such an object with two points.
\end{theoremA}

A nonabelian finite quotient always exists for $N>1$. If $2\mid N$, use
$\Q(i,2^{1/4})$, with group $D_4$. If an odd prime $\ell$ divides $N$, use
$\Q(\zeta_\ell,\ell^{1/\ell})$, with group $\Z/\ell\rtimes(\Z/\ell)^\times$. Both are
unramified outside $N\infty$. So Theorem~A applies for every $N>1$.

For $N=23$ the splitting field of $X^3-X-1$ gives a surjection $\Pi\to S_3$,
so the obstruction applies with six points (Example~\ref{ex23}). The proof uses
only that every local group acts through a cyclic quotient in a finite quotient
of $\Pi$, and that the gluing data along an edge are an isomorphism of finite
sets with an action of the local group. Two actions on sets of the same size, each
free modulo the same kernel, are isomorphic. No choice of paths enters. The same argument applies over
a global function field (Remark~\ref{functionfield}). There Drinfeld's lemma
produces $\Pi\times\Pi$ from the product of two curves over the constant field,
which is not a local block. So Theorem~A locates the difficulty. It does not
show that the problem over $\Z$ is harder than over a function field.

\subsection{Choosing the paths}
The obstruction disappears once the identifications along the edges are fixed.
Choose for each $p\in S$ an element $F_p$ in the Frobenius conjugacy class of $\Pi$
at $p$. The rigidified category $\cC_F$ (Definition~\ref{def:rig}) consists of
finite sets with three continuous actions $a,b,c$ of $\Pi$ such that $a(F_p)$ and
$b(F_p)$ commute and $c(F_p)=a(F_p)b(F_p)$ for every $p\in S$. Call the family $F$
\emph{exhaustive} if its image in every finite quotient of $\Pi$ is the whole quotient.

\begin{theoremB}[Theorems~\ref{exhaustive} and~\ref{selected}]
\begin{enumerate}
\item If $F$ is exhaustive, the comparison $\Fin(\Pi\times\Pi)\to\cC_F$ is an equivalence.
\item If $\pi\colon\Pi\to Q$ is a surjection onto a finite nonabelian group and
$\sigma$ is an automorphism of $Q$ with $\sigma(\pi(F_p))=\pi(F_p)^{-1}$ for every
$p\in S$, then the comparison is not essentially surjective.
\item Exhaustive families exist for every $N$. For $N=23$ there are also
families as in~(2).
\end{enumerate}
\end{theoremB}

Imposing the relations at all conjugates of all Frobenius elements is a special
case of~(1) by Chebotarev density (Corollary~\ref{allconj}). Part~(3) shows that
the product is not determined by the local relations together with some choice of
paths. It depends on the choice. The proof of~(1) uses only that the family meets
every coset of every open normal subgroup, not that its elements are Frobenius
elements. We do not claim that exhaustiveness is necessary.

\begin{theoremC}[Propositions~\ref{cartier} and~\ref{higher}]
For a diagram of schemes, replacing every vertex by its product with the
stack $[\Spec\Z[t]/(t^n)/\Gm]$ does not change the finite covers. For a diagram
of topoi, neither does passing to the $\infty$-topoi of the vertices.
\end{theoremC}

\subsection{What follows}
Within graph-shaped descent data of this type, Theorems~A and~C show the following.
A diagram whose finite covers are those of $\Pi\times\Pi$ must contain a vertex
that is not a local block, or an edge of another kind. Otherwise one must supply
rigidified identifications that are not part of the gluing. Gluing data with higher
cells, edges between global vertices and blocks at ramified primes or at $\infty$
are not covered. The restricted construction of \cite{V2} contains a non-local vertex.
Its separated stratum is a product of copies of the étale topos of the base, defined by
a coordinatewise site, and its finite covers are classified by $\Pi^J$
\cite[Proposition~2.2]{V2}. Theorem~A shows that this input
cannot be replaced by gluing along local blocks at one or two primes.
Section~\ref{sec:open} lists what remains open.

\subsection{Related work}
Connes and Consani \cite{CC} construct the absolute $\F_1$-arithmetic curve
$(\Spec\Z)_{\F_1}$ by pulling back the $\F_1$-structure sheaf of the arithmetic site to
$\Spec\Z$. They relate its points over perfectoid fields to untilts. Chojecki \cite{Cho}
defines shtukas with moving legs on spaces with an $\mathbf R_{\ge1}$-flow, using
orbit-incidence divisors on the action nerve, and studies descendability criteria for
arithmetic descent. Neither treats the finite covers of a two-leg space by gluing local
data, which is the question here.

This paper continues a series. The two-leg comparison problem was set up
group-theoretically in \cite{DA}. A restricted geometry with the product inserted as the
separated stratum is constructed in \cite{V2}. Companion papers study how much of the
diagonal pullback is recovered from closed fibres \cite{Links} and ordered modifications
at collisions \cite{Chains}. The present results explain why the input of \cite{V2}
cannot be replaced by gluing along local blocks in the sense of
Definition~\ref{def:standard}, that is, by graph-shaped data without higher cells.

\subsection{Conventions}
Profinite groups act continuously on finite sets. For a profinite group $G$,
$\Fin(G)$ is the category of finite continuous $G$-sets, equivalently finite
locally constant sheaves on the classifying topos $\cB G$. Permutations compose
from right to left. A Galois category is as in \cite[Exp.~V]{SGA1}.

\section{Finite descent data}\label{sec:fdd}

\begin{definition}\label{def:diagram}
A \emph{diagram of groups} $\cD$ consists of a graph with vertex set $V$ and edge set $E$,
a profinite group $G_v$ for each $v\in V$, and for each edge $e$ with endpoints
$v,w$ a profinite group $H_e$ with continuous homomorphisms
$\alpha_e\colon H_e\to G_v$ and $\beta_e\colon H_e\to G_w$.
\end{definition}

\begin{definition}\label{def:fdd}
An object of $\FDD(\cD)$ is a family $(E_v)_{v\in V}$ with $E_v\in\Fin(G_v)$,
together with isomorphisms $\phi_e\colon\alpha_e^*E_v\to\beta_e^*E_w$ in $\Fin(H_e)$
for every edge $e$. A morphism is a family of equivariant maps compatible with
the $\phi_e$.
\end{definition}

Suppose the $G_v$ and $H_e$ are the fundamental groups of connected pointed topoi
whose finite locally constant objects form Galois categories. Suppose also that the
$\alpha_e,\beta_e$ are induced by geometric morphisms together with paths between the
images of the base points. Then $\FDD(\cD)$ is the $2$-limit of the categories of finite
locally constant objects along inverse images. For a diagram of schemes we likewise
write $\FDD$ for the $2$-limit of the categories $\FEt$. We take these as definitions and
do not compare them with other gluing procedures.

\begin{remark}\label{conj}
Replacing $\alpha_e$ by $g\alpha_eg^{-1}$ for some $g\in G_v$ gives an equivalent
category. Compose $\phi_e$ with the action of $g$ on $E_v$. Thus only the conjugacy
classes of the edge maps matter. In particular, the decomposition maps $\iota_p$ may
be used although they are only defined up to conjugation.
\end{remark}

\begin{lemma}\label{galois}
Let $\cD$ be a diagram with connected graph, and let $v_0\in V$. The functor
$\omega\colon(E_v)\mapsto E_{v_0}$ makes $\FDD(\cD)$ a Galois category.
\end{lemma}
\begin{proof}
Finite limits and finite colimits are computed vertexwise, since restriction along
$\alpha_e$ and $\beta_e$ preserves them. The same holds for quotients by finite
groups of automorphisms. A morphism $f$ factors vertexwise as a strict epimorphism
onto its image followed by the inclusion of the image, which is a direct summand.
The images and their complements correspond under the $\phi_e$, so this is a
factorization in $\FDD(\cD)$. This holds for any number of vertices and edges,
since all objects are finite and everything is computed vertexwise.
The functor $\omega$ is exact. Let $f$ be a morphism with
$\omega(f)$ bijective. If $f_v$ is bijective and $e$ joins $v$ to $w$, then $f_w$ is
bijective, since $\phi_e$ identifies the underlying sets of $E_v$ and $E_w$ compatibly
with $f$. By connectedness every $f_v$ is bijective, so $\omega$ is conservative.
These are the axioms G1--G6 of \cite[Exp.~V, \S4]{SGA1}, see also
\cite[Exp.~V, D\'ef.~5.1]{SGA1}.
\end{proof}

We write $\pi_1(\cD)$ for the profinite group with $\FDD(\cD)\simeq\Fin(\pi_1(\cD))$.

\begin{definition}\label{def:standard}
Fix $N$ and $S$ as in the introduction. A \emph{local block} at $(p,q)\in S^2$ is the
group $H_p\times H'_q$ with $H_p\in\{G_p,U_p\}$ and $H'_q\in\{G_q,U_q\}$. A
\emph{standard diagram} has the following vertices and edges.
\begin{enumerate}
\item Global vertices $1,2,\Delta$ with $G_v=\Pi$. Some of them may be absent.
\item Block vertices $b$, each with a local block $H_{p_b}\times H'_{q_b}$.
\item For each block $b$, possibly an \emph{axis-one edge} to $1$ with group $H_{p_b}$,
maps $\iota_{p_b}$ and $x\mapsto(x,1)$, possibly an \emph{axis-two edge} to $2$
with group $H'_{q_b}$, maps $\iota_{q_b}$ and $y\mapsto(1,y)$, and, if $p_b=q_b$
and $H_{p_b}=H'_{q_b}$, possibly a \emph{diagonal edge} to $\Delta$ with group
$H_{p_b}$, maps $\iota_{p_b}$ and $x\mapsto(x,x)$.
\end{enumerate}
\end{definition}

Here $\iota_p$ on $U_p$ denotes the induced map $U_p\to\Pi$. Each edge may use its
own representative of the conjugacy class of $\iota_p$. By Remark~\ref{conj} this does
not change $\FDD(\cD)$ up to equivalence, but the proofs below do not use it. Blocks with $p=q$ are
the same-prime blocks given by Drinfeld's lemma. Blocks with $p\neq q$ are the external
mixed-prime rectangles. The underlying graph has no other edges.

\begin{definition}\label{def:comparison}
Let $\cD$ be a diagram of groups with vertices $1$, $2$ and $\Delta$ of group $\Pi$,
for instance a standard diagram. A \emph{comparison} for $\cD$ is an exact functor
$c\colon\Fin(\Pi\times\Pi)\to\FDD(\cD)$ such that the composite with restriction
to the global vertex $1$, $2$, respectively $\Delta$, is isomorphic to restriction along
$g\mapsto(g,1)$, $g\mapsto(1,g)$, respectively $g\mapsto(g,g)$.
\end{definition}

Comparisons exist: on a block at $(p,q)$ use restriction along $\iota_p\times\iota_q$
and identity gluing isomorphisms. Only the restrictions to global vertices enter the
proofs below.

\begin{lemma}\label{free}
Let $H$ be a profinite group, $Q$ a finite group and $\psi,\psi'\colon H\to Q$
continuous homomorphisms with $\ker\psi=\ker\psi'$. Consider the finite $H$-sets
with underlying set $Q$ and actions $h\cdot x=\psi(h)x$, $h\cdot x=\psi'(h)x$ and
$h\cdot x=x\psi'(h)^{-1}$. They are pairwise isomorphic.
\end{lemma}
\begin{proof}
Put $K=\ker\psi=\ker\psi'$. In each case $K$ acts trivially and $H/K$ acts freely,
since left and right multiplications in a group are free. A finite set with a free
action of the finite group $H/K$ is a disjoint union of $|Q|/|H/K|$ copies of $H/K$
with left translation. So all three are isomorphic.
\end{proof}

\section{The obstruction}\label{sec:nogo}

\begin{theorem}\label{nogo}
Let $\cD$ be a standard diagram with connected graph that contains the global vertices
$1$, $2$ and $\Delta$. Let $\pi\colon\Pi\to Q$ be a continuous surjection onto a finite
nonabelian group. Then there is a connected object $E_\pi$ of $\FDD(\cD)$ with
$|Q|$ points such that $E_\pi\not\cong c(X)$ for every comparison $c$ and every
$X\in\Fin(\Pi\times\Pi)$.
\end{theorem}

\begin{proof}
For $p\in S$ the group $\pi(\iota_p(G_p))$ is a quotient of $U_p\cong\hZ$, hence
cyclic, since $p$ is unramified in the extension cut out by $\pi$. For each prime $p$
fix one representative $\iota_p$. An edge of $\cD$ may use a conjugate
$g\iota_pg^{-1}$ instead. Then $\pi\circ g\iota_pg^{-1}$ has the same kernel as
$\pi\circ\iota_p$. Write $\lambda(x)$ for left multiplication by $x$ on the set $Q$
and $\rho(x)$ for right multiplication by $x^{-1}$.

On the global vertices put $E_1=E_2=Q$ with $g$ acting by $\lambda(\pi(g))$, and
$E_\Delta=Q$ with trivial action. On a block $b$ at $(p,q)$ put $E_b=Q$ with
\[
 (x,y)\longmapsto
 \begin{cases}
 \lambda\bigl(\pi\iota_p(x)\bigr)\,\lambda\bigl(\pi\iota_p(y)\bigr)^{-1}, & p=q,\\[2pt]
 \lambda\bigl(\pi\iota_p(x)\bigr)\,\rho\bigl(\pi\iota_q(y)\bigr), & p\neq q.
 \end{cases}
\]
In the first case $\pi\iota_p(H_p)$ is cyclic, so $y\mapsto\lambda(\pi\iota_p(y))^{-1}$
is a homomorphism commuting with the first factor. In the second case left and right
multiplications commute. So each $E_b$ is an $H_p\times H'_q$-set.

We give the gluing isomorphisms. On an axis-one edge the global side is $Q$ with $x$
acting by left multiplication through $\pi$ composed with the edge's representative,
and the block side is $Q$ with $x$ acting by $\lambda(\pi\iota_p(x))$. On an axis-two
edge the global side is $Q$ with $y$ acting by left multiplication through $\pi$
composed with the edge's representative. The block side is $Q$ with $y$ acting by
$\lambda(\pi\iota_q(y))^{-1}$ if $p=q$, or by $\rho(\pi\iota_q(y))$ if $p\neq q$.
In the first case $y\mapsto\pi\iota_q(y)^{-1}$ is a homomorphism, since its image is
cyclic. In all cases the homomorphisms involved have the same kernel, so
Lemma~\ref{free} provides an isomorphism. On a diagonal edge $(x,x)$ acts on $E_b$ by
$\lambda(\pi\iota_p(x))\lambda(\pi\iota_p(x))^{-1}=\id$, which matches $E_\Delta$, and we
take the identity. This defines $E_\pi$. A subobject consists of stable subsets at the vertices that
correspond under every $\phi_e$. At vertex $1$ it is empty or everything, since $E_1$
is transitive. By connectedness of the graph the same holds at every vertex.
So $E_\pi$ is connected.

Suppose $E_\pi\cong c(X)$. Restricting to $\Delta$ shows that $(g,g)$ acts trivially
on the underlying set $X$ for every $g\in\Pi$. Hence $(1,g)$ acts as the inverse of
$(g,1)$. Since $(g,1)$ commutes with $(1,h)$ in $\Pi\times\Pi$, the action of $(g,1)$
commutes with that of $(h,1)^{-1}$, hence with that of $(h,1)$. So the restriction of
$X$ to the first axis is a $\Pi$-set on which $\Pi$ acts through an abelian quotient.
It is isomorphic to $E_1$, on which $\Pi$ acts through the faithful action $\lambda$
of the nonabelian group $Q$. This is a contradiction.
\end{proof}

\begin{remark}\label{nodiagonal}
The diagonal vertex is needed for this argument. Without it, the $\Pi\times\Pi$-set $Q$
with $(g,h)\cdot x=\pi(g)x\pi(h)^{-1}$ matches $E_1$ and, after Lemma~\ref{free}, $E_2$ at
the global vertices. It need not match $E_b$ at a same-prime block. In the two-leg data of \cite{DA} the diagonal enters through the condition
that a local pair restricted to the diagonal equals the diagonal section at that prime.
The vertex $2$ and the structure of the blocks are used only to construct $E_\pi$. The
contradiction uses only $E_1$ and $E_\Delta$.
\end{remark}

\begin{remark}\label{functionfield}
Let $K$ be a global function field with constant field $\F_q$, let $\Pi$ be the
fundamental group of a dense open subscheme of its smooth projective model, and let
$S$ be the set of closed points of that open subscheme. Local blocks and standard diagrams are defined as above.
The proof of Theorem~\ref{nogo} applies verbatim, since the only arithmetic input is
that unramified local images are procyclic. Over $K$, Drinfeld's lemma realizes
$\Pi\times\Pi$ as the fundamental group of the product of two copies of the curve over
$\F_q$, divided by one partial Frobenius. That space is not a local block, and its
finite covers are not determined by data at individual places. Theorem~\ref{nogo}
therefore separates the two cases only through the existence of such a vertex. Over
$\Z$ no corresponding product over a base field is available.
\end{remark}

\begin{example}\label{ex:ff}
Let $q$ be prime to $6$ and $U=\Spec\F_q[t,1/(4-27t^2)]$, with $\Pi=\pi_1^\et(U)$.
The cubic $f=X^3-X-t$ has discriminant $4-27t^2$, which is a unit on $U$. Since $f$ is
monic with unit discriminant, $\mathcal O_U[X]/(f)$ is finite étale of degree $3$ over $U$.
\begin{itemize}
\item $f$ is irreducible over $\overline{\F}_q(t)$. It is monic over the integrally closed
ring $\overline{\F}_q[t]$, so a root would be a polynomial $r$ with $r^3-r=t$. This is
impossible by degree.
\item The discriminant is not a square in $\overline{\F}_q(t)$. Since the characteristic is
not $2$ or $3$, the polynomial $4-27t^2$ has two distinct simple zeros.
\end{itemize}
So the Galois group of $f$ over $\overline{\F}_q(t)$ is $S_3$. The Galois closure of
$\mathcal O_U[X]/(f)$ is a finite étale $S_3$-torsor over $U$ with constant field $\F_q$, and
it is geometrically connected. This gives a surjection $\pi\colon\Pi\to S_3$, which remains
surjective on $\pi_1(U_{\overline{\F}_q})$. If moreover $23\nmid q$, then $t=1$ is a point of
$U$, and the fibre there is cut out by the reduction of $X^3-X-1$, the polynomial of
Example~\ref{ex23} below.

For every connected standard diagram over $U$ containing the three global vertices,
Theorem~\ref{nogo} gives a six-point object not coming from $\Pi\times\Pi$, exactly as over
$\Z[1/23]$. On the other hand, write $\FEt(W)$ for the $\Frob_1$-equivariant finite étale
covers of $U\times_{\F_q}U$. Drinfeld's lemma \cite[Thm.~8.1.4]{Lau} identifies $\FEt(W)$
with $\Fin(\Pi\times\Pi)$. It is stated there for
$(\overline U\times_{\overline{\F}_q}\overline U)/(F_1^{\Z}\times F_2^{\Z})$ with
$\overline U=U\otimes\overline{\F}_q$. Composing this equivalence with a comparison in the
sense of Definition~\ref{def:comparison} gives a functor $\FEt(W)\to\FDD(\cD)$. By
Theorem~\ref{nogo} no such composite is an equivalence, since $E_\pi$ is not in its
essential image. The product over $\F_q$ is a vertex of a kind that standard diagrams do
not contain (Remark~\ref{functionfield}).
\end{example}

\begin{remark}\label{bassserre}
By Lemma~\ref{galois}, $\pi_1(\cD)$ is the profinite colimit of the graph of profinite
groups underlying $\cD$. This is as in \cite{Rib}, except that the edge maps, such as
$\iota_p$ on $G_p$, need not be injective. It is topologically generated by the images of
the vertex groups together with one generator for each edge outside a maximal subtree.
When there are infinitely many such edges, these generators need not converge to $1$. Theorem~\ref{nogo}
and Proposition~\ref{cycle} are the corresponding statements about finite quotients. We
have stated them in terms of descent data. In that form the role of the gluing
isomorphisms, and hence of the choice of paths in Section~\ref{sec:rig}, is visible.
\end{remark}

\begin{proposition}\label{cycle}
Let $\cD$ be a standard diagram with connected graph containing the vertices $1$ and $2$.
If the graph contains a cycle, then $\FDD(\cD)$ contains a connected object with
two points which is trivial at every vertex and is not isomorphic to $c(X)$ for any
comparison $c$.
\end{proposition}

\begin{proof}
Put $E_v=\{0,1\}$ with trivial action at every vertex. Choose an edge $e_0$ on a simple cycle.
Let $\phi_{e_0}$ be the transposition and every other $\phi_e$ the identity. The
composite of the gluing isomorphisms around the cycle is the transposition. Hence no
subset $\{0\}$ or $\{1\}$ at the vertices is compatible with all $\phi_e$, and the
object is connected. If it were isomorphic to $c(X)$, both axes would act trivially
on $X$. Since $(g,1)$ and $(1,h)$ generate $\Pi\times\Pi$, $X$ would be a trivial
$\Pi\times\Pi$-set with two points. Its image under the exact functor $c$ is the
coproduct of two terminal objects, which is not connected.
\end{proof}

\begin{remark}\label{count}
Consider the subgraph on the three global vertices and $k$ blocks attached to at least
two global vertices each. It has $3+k$ vertices and at least $2k$ edges. A graph with at
least as many edges as vertices has a cycle, so this happens once $k\ge3$. Hence such
diagrams already have the two-point obstruction, and Theorem~\ref{nogo} adds information
mainly for trees.
\end{remark}

\begin{example}\label{ex23}
Let $N=23$. The polynomial $X^3-X-1$ has discriminant $-23$, which is not a square, and
it is irreducible modulo $2$. Its splitting field is therefore an $S_3$-extension of $\Q$
unramified outside $23\infty$. It is not totally real, since the discriminant is negative.
It gives a surjection $\pi\colon\Pi\to S_3$. Theorem~\ref{nogo}
provides an object with six points for every connected standard diagram over
$\Z[1/23]$ containing the three global vertices. The proof works with any choice of
representatives $\iota_p$ in their conjugacy classes. Thus the obstruction holds
whatever paths are used to present $\pi_1(\cD)$.
\end{example}

\begin{example}\label{ex:tree}
Over $\Z[1/23]$ take the tree with the three global vertices and a single block $b$ with
group $U_2\times U_2$, joined to $1$, $2$ and $\Delta$. The cubic $X^3-X-1$ has no root
modulo $2$, so $\pi(\iota_2(\Frob_2))$ is a $3$-cycle. After conjugation, choose $\iota_2$
so that $\pi\iota_2(\Frob_2)=(123)$.
The object $E_\pi$ of Theorem~\ref{nogo} is as follows.
\begin{itemize}
\item $E_1=E_2=S_3$ with left multiplication through $\pi$, and $E_\Delta=S_3$ with
trivial action.
\item $E_b=S_3$, on which $(\Frob,1)$ acts by left multiplication by $(123)$ and
$(1,\Frob)$ by left multiplication by $(132)$. The two commute and their product is the
identity, which matches $E_\Delta$ on the diagonal edge.
\end{itemize}
On the axis-one and diagonal edges the gluing isomorphism is the identity. On the
axis-two edge the global side has $\Frob$ acting by $(123)$ and the block side by $(132)$.
Left multiplication by $(12)$ intertwines them, since $(12)(123)(12)=(132)$. The six-point
object is connected, and it does not come from $\Pi\times\Pi$. Here there are no cycles,
so Proposition~\ref{cycle} does not apply. The block imposes a relation only at the class
of $\Frob_2$, up to the conjugation absorbed by the gluing isomorphism.
\end{example}

\begin{corollary}\label{nogocor}
Let $\cD$ be a connected diagram of groups containing vertices $1,2,\Delta$ with group
$\Pi$, and let $c$ be a comparison as in Definition~\ref{def:comparison}. If $c$ is
an equivalence and $\Pi$ has a nonabelian finite quotient, then $\cD$ is not a standard
diagram. In particular, $\cD$ contains a vertex whose group is not a local block at
unramified primes, an edge not of the three standard kinds, or an edge map that is not a
conjugate of the standard one.
\end{corollary}
\begin{proof}
This is the contrapositive of Theorem~\ref{nogo}.
\end{proof}

The corollary does not apply to diagrams containing a vertex such as $\cB(\Pi\times\Pi)$,
which is attached along the full groups. Such a vertex is the separated stratum of
\cite[Proposition~2.2]{V2}.

\section{Rigidified diagrams}\label{sec:rig}

The gluing isomorphisms of Definition~\ref{def:fdd} are part of the data of an object.
The construction in the proof of Theorem~\ref{nogo} uses this freedom. We now fix
the identifications. The resulting category corresponds to a diagram whose gluing
loops are killed by a fixed system of paths.

\begin{definition}\label{def:rig}
A \emph{Frobenius system} is a family $F=(F_p)_{p\in S}$ with $F_p\in\Pi$ in the
Frobenius conjugacy class at $p$. Let $\cC_F$ be the category of finite sets $E$ with
three continuous actions $a,b,c$ of $\Pi$ such that, for all $p\in S$,
\begin{equation}\label{rel}
 a(F_p)\,b(F_p)=b(F_p)\,a(F_p),\qquad c(F_p)=a(F_p)\,b(F_p).
\end{equation}
Morphisms are maps equivariant for $a$, $b$ and $c$. The \emph{comparison}
$\Fin(\Pi\times\Pi)\to\cC_F$ sends $X$ to its restrictions $a(g)=(g,1)$, $b(g)=(1,g)$
and $c(g)=(g,g)$.
\end{definition}

An object of $\cC_F$ is an object of $\FDD$ for the standard diagram with one
same-prime block $U_p\times U_p$ at each $p\in S$ and all three edges, in which every
underlying set is $E$, every gluing isomorphism is the identity, and every edge map
sends a generator of $U_p$ to $F_p$. The relations \eqref{rel} say that the block
actions exist.

\begin{definition}\label{def:exh}
A Frobenius system $F$ is \emph{exhaustive} if for every open normal subgroup
$M\subset\Pi$ the map $S\to\Pi/M$, $p\mapsto F_pM$, is surjective.
\end{definition}

\begin{theorem}\label{exhaustive}
If $F$ is exhaustive, the comparison $\Fin(\Pi\times\Pi)\to\cC_F$ is an equivalence.
\end{theorem}

\begin{proof}
The comparison is fully faithful, since $\Pi\times\Pi$ is generated by the subgroups
$\Pi\times1$ and $1\times\Pi$. Let $(E,a,b,c)$ be an object. The kernels of $a$, $b$ and
$c$ are open, so their intersection contains an open normal subgroup $M$. For $g\in\Pi$
choose $p$ with $F_p\in gM$. Then \eqref{rel} gives
\[
 a(g)b(g)=b(g)a(g),\qquad c(g)=a(g)b(g)\qquad(g\in\Pi).
\]
For $g,h\in\Pi$ we compute $c(gh)$ in two ways:
\[
 a(g)a(h)b(g)b(h)=c(gh)=c(g)c(h)=a(g)b(g)a(h)b(h).
\]
Hence $a(h)b(g)=b(g)a(h)$ for all $g,h$. Thus $(g,h)\mapsto a(g)b(h)$ is a continuous
action of $\Pi\times\Pi$ on $E$. Its restrictions are $a$, $b$ and $c$, so the comparison is
essentially surjective.
\end{proof}

\begin{theorem}\label{selected}
Let $\pi\colon\Pi\to Q$ be a continuous surjection onto a finite nonabelian group and
$\sigma$ an automorphism of $Q$. Suppose $\sigma(\pi(F_p))=\pi(F_p)^{-1}$ for all $p\in S$.
Then the set $Q$ with
\[
 a(g)=\lambda(\pi(g)),\qquad b(g)=\lambda(\sigma\pi(g)),\qquad c(g)=\id
\]
is an object of $\cC_F$ that is not isomorphic to the restriction of any
$\Pi\times\Pi$-set.
\end{theorem}

\begin{proof}
For $x=\pi(F_p)$ we have $b(F_p)=\lambda(x^{-1})$, which commutes with $\lambda(x)$, and
$a(F_p)b(F_p)=\id=c(F_p)$. So \eqref{rel} holds. If the object came from a
$\Pi\times\Pi$-set, then the diagonal would act trivially. The last paragraph of the
proof of Theorem~\ref{nogo} shows that $a$ would then factor through an abelian quotient.
But $\lambda\circ\pi$ is faithful on the nonabelian group $Q$.
\end{proof}

\begin{proposition}\label{exist}
\begin{enumerate}
\item For every $N$ there is an exhaustive Frobenius system.
\item For $N=23$ there is a Frobenius system satisfying the hypothesis of
Theorem~\ref{selected} for $\pi\colon\Pi\to S_3$ from Example~\ref{ex23} and
$\sigma=\Ad_{(12)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For every $p\in S$ the Frobenius conjugacy class maps onto the Frobenius conjugacy class
in each finite quotient. Thus $F_p$ may be chosen with any prescribed image in that class.

(1) Open normal subgroups of $\Pi$ correspond to finite Galois extensions of $\Q$
inside the countable field $\overline{\Q}$. Hence there are countably many of them. Enumerate the pairs $(M_k,x_k)$ with $M_k$ open
normal and $x_k\in\Pi/M_k$. By the Chebotarev density theorem \cite[Ch.~VII, Thm.~13.4]{Neu}
infinitely many $p\in S$ have Frobenius class in $\Pi/M_k$ containing $x_k$. Choose
inductively distinct primes $p_k$ of this kind and $F_{p_k}$ with image $x_k$. Choose the
remaining $F_p$ arbitrarily.

(2) The set $\{1,(12),(123),(132)\}$ meets every conjugacy class of $S_3$. Each of its
elements $x$ satisfies $(12)x(12)=x^{-1}$. Choose $F_p$ with $\pi(F_p)$ in this set.
\end{proof}

\begin{corollary}\label{allconj}
Suppose the relations \eqref{rel} are imposed for all elements of the Frobenius classes,
that is, at $uF_pu^{-1}$ for all $u\in\Pi$ and $p\in S$, with the same $u$ in $a$, $b$
and $c$. Then the resulting category is equivalent to $\Fin(\Pi\times\Pi)$.
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{exhaustive} only uses that the elements at which \eqref{rel}
holds meet every coset of every open normal subgroup. By Chebotarev density every element
of a finite quotient lies in the Frobenius class of some $p\in S$.
\end{proof}

\begin{remark}\label{target}
Conjugating all three actions by one permutation of $E$ preserves \eqref{rel} and
imposes nothing. In $\FDD$ the gluing isomorphism on each edge absorbs an independent
conjugation, so a standard diagram imposes the relations only up to edgewise conjugation
(Theorem~\ref{nogo}). Imposing them at one representative per prime is not enough either
(Theorem~\ref{selected}). Corollary~\ref{allconj} imposes them at every $uF_pu^{-1}$, with
the same $u$ in $a$, $b$ and $c$.
\end{remark}

\begin{remark}\label{rigvsDA}
The rigidified relations \eqref{rel} involve one prime at a time. For exhaustive $F$
the proof of Theorem~\ref{exhaustive} shows that $a(\Pi)$ and $b(\Pi)$ commute. With
global copies present, it is the multiplicativity of the diagonal action $c$ that forces
this commutation. In \cite{DA} the leg groups are generated by local images and there are
no global copies, and the mixed-prime hypothesis of \cite[Theorem~1(i)]{DA} plays this role.
An exhaustive system never satisfies the hypothesis of Theorem~\ref{selected}: inversion
would then be an automorphism of $Q$, which forces $Q$ to be abelian. The Frobenius system in Theorem~\ref{exhaustive} is a
fixed input. By Theorem~\ref{selected} and Proposition~\ref{exist} the conclusion fails
for some other systems. So the local relations do not determine the outcome without
specifying the system.
\end{remark}

\section{Thickenings and higher descent}\label{sec:thick}

\begin{proposition}\label{cartier}
Let $X$ be a scheme and $n\ge1$. Let $\Gm$ act on $X[t]/(t^n)=X\times_\Z\Spec\Z[t]/(t^n)$
by scaling $t$, and let $\mathcal X_n=[X[t]/(t^n)/\Gm]$. Pullback along
$\mathcal X_n\to X$ is an equivalence $\FEt(X)\to\FEt(\mathcal X_n)$.
\end{proposition}

\begin{proof}
Put $Y=X[t]/(t^n)$, let $r\colon Y\to X$ be the projection and $i\colon X\to Y$ the zero
section. Finite étale covers of $\mathcal X_n$ are $\Gm$-equivariant finite étale covers
of $Y$, by fppf descent along $Y\to\mathcal X_n$. The closed immersion $i$ is a nilpotent
thickening, hence a universal homeomorphism. By topological invariance of the small
étale site \cite[Section~04DY]{Stacks}, $i^*$ is an equivalence between étale $Y$-schemes
and étale $X$-schemes. Since $ri=\id$, its quasi-inverse is $r^*$. Both functors preserve
finiteness, so they restrict to an equivalence $\FEt(Y)\simeq\FEt(X)$. For locally
noetherian $X$ this is also \cite[Exp.~I, Thm.~8.3]{SGA1}. The same holds for $\Gm\times Y$ and $\Gm\times X$.

Let $E=r^*E_0$ with $E_0\in\FEt(X)$. The action and projection maps
$\Gm\times Y\to Y\to X$ coincide, since $\Gm$ acts over $X$. Hence an equivariant structure
on $E$ is an automorphism of the pullback of $E_0$ to $\Gm\times X$, normalized at the unit
section, that satisfies the cocycle condition. Such an automorphism is a section of the
finite étale $X$-scheme $I=\mathrm{Isom}_X(E_0,E_0)$ over $\Gm\times X$. We compare it with
the pullback of the identity section. The locus where two sections of an unramified
separated morphism agree is open and closed. It contains the unit section. Every fibre of
$\Gm\times X\to X$ is connected and meets the unit section. So the two sections agree,
and the equivariant structure is the trivial one. The same argument shows that every
morphism of finite étale covers of $Y$ is equivariant. Hence $\FEt(\mathcal X_n)\simeq\FEt(Y)\simeq\FEt(X)$.
\end{proof}

Consequently, replacing each vertex of a diagram of schemes by its product with
$\mathcal X_n$ over the base, and each edge map by its product with the identity,
yields an equivalent category $\FDD$. This statement concerns diagrams of schemes.
It does not apply to the classifying topoi of local blocks, and it says nothing about
diagrams with new edges, such as fusion maps. We have not extended it to arbitrary
ringed topoi.

\begin{proposition}\label{higher}
Let $\cD$ be a diagram of topoi indexed by vertices and edges as above. Replace each
topos by its $\infty$-topos of sheaves of spaces and each inverse image by the induced
functor. Then the $0$-truncated objects of the limit of these $\infty$-categories form a
category equivalent to the $2$-limit of the underlying $1$-categories. In particular,
its finite locally constant $0$-truncated objects form $\FDD(\cD)$.
\end{proposition}

\begin{proof}
The $0$-truncated objects of the $\infty$-topos of sheaves of spaces on a topos $\mathcal T$
form a category equivalent to $\mathcal T$, and geometric morphisms of topoi induce
geometric morphisms of the associated $1$-localic $\infty$-topoi \cite[\S6.4.5]{HTT}. Inverse images are left exact,
hence preserve $0$-truncated objects \cite[Prop.~5.5.6.16]{HTT}. Mapping spaces in a limit
of $\infty$-categories are limits of mapping spaces. The index category has only
edge-to-vertex morphisms and no composable pair of non-identity morphisms. The limit of a
diagram of spaces over it is the single homotopy pullback of
$\prod_v M_v\to\prod_e(M_e\times M_e)\leftarrow\prod_e M_e$, where the right map is the
diagonal. Products and homotopy pullbacks of discrete spaces are discrete. So mapping spaces
between objects that are $0$-truncated at each vertex are discrete, and the full subcategory
of such objects is the $2$-limit of the $1$-categories of $0$-truncated objects. An object
of the limit is $0$-truncated exactly when its components are. Indeed, the projections
to the vertices are left exact and preserve $0$-truncated objects \cite[Prop.~5.5.6.16]{HTT}.
Conversely, mapping spaces into an object with $0$-truncated components are discrete by the
computation above.
\end{proof}

Hence the objects of Theorem~\ref{nogo} and Proposition~\ref{cycle} persist after
$\infty$-sheafifying the same diagram. This does not address descent data indexed by
categories with higher simplices, such as triple overlaps with cocycle conditions. There
higher cells can impose new relations on finite covers.

\section{What remains open}\label{sec:open}

The theorems concern finite locally constant objects, that is fundamental groups.
They leave the following possibilities open.
\begin{enumerate}
\item \emph{A non-local vertex.} A vertex whose group is not a product of two local
groups, attached along groups that are not procyclic in finite quotients. The
separated stratum of \cite{V2} is of this kind, but it is inserted.
A geometric source for such a vertex would have to be global in nature.
\item \emph{Rigidification from geometry.} A geometric mechanism that fixes the
identifications along all local edges coherently, for instance with an exhaustive family
of Frobenius representatives in the sense of Definition~\ref{def:exh}. By
Theorem~\ref{selected} some rigidifications fail, so such a mechanism has to single out
a suitable family. We do not know whether exhaustiveness is necessary.
\item \emph{Gluing data of another shape.} Descent data indexed by categories with
higher simplices, with cocycle conditions on triple overlaps, or with edges between
global vertices. Proposition~\ref{higher} does not apply to these.
\item \emph{Other coefficients.} Coherent sheaves, vector bundles with Frobenius structure,
or archimedean data. These are not controlled by finite covers.
\item \emph{Ramified primes and $\infty$.} At primes dividing $N$ the local images need
not be cyclic, and the same-prime part of the proof of Theorem~\ref{nogo} does not apply.
Blocks at the real place are not considered.
\end{enumerate}
Over a function field, (1) is supplied by the product of curves over the finite field
(Remark~\ref{functionfield}). The theorems above show that, over $\Z$ as over a function
field, it is not supplied by local blocks.

\subsection*{Verification}
A script accompanying this paper checks the finite statements used in the proofs.
It checks the block actions on the regular representation of $S_3$ and the
cycle types in Lemma~\ref{free}. It checks Theorem~\ref{exhaustive} with $\Pi$ replaced
by $S_3$ (degrees $2$, $3$, $4$) and by $S_4$ (degrees $2$, $3$), on all triples of
homomorphisms into $\Sym(n)$. With all elements as representatives every admissible
triple comes from the product. For Theorem~\ref{selected} it uses $S_3$ with the
representatives $\{1,(12),(123)\}$, one in each conjugacy class and all inverted by
$\Ad_{(12)}$. Already six labelled triples of degree three do not come from the product.
It also checks the six-point object of Theorem~\ref{selected} directly, the Frobenius
type and gluing isomorphism in Example~\ref{ex:tree}, and the value $-23$ of the
discriminant at $t=1$ in Example~\ref{ex:ff}. The other assertions of Example~\ref{ex:ff}
are proved in the text and are not checked by the script. The script uses only the Python standard library and is included as
an ancillary file.

\end{document}